\documentclass[11pt]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\cl}{cl}
\title{Small Separators and Extremal Flexible Circuits in Three-Dimensional Rigidity}
\author{requirebuzz}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We give a sharp five-vertex threshold for the proper-amalgam rank formula in generic three-dimensional bar-and-joint rigidity; a double banana defeats it across six vertices. An application gives a purely combinatorial rank criterion on graphs of treewidth at most five. Independently, we determine the least order of a flexible rigidity circuit of any given number of degrees of freedom, both without a connectivity constraint and under three- or four-connectivity. The formulas and equality cases imply the proposed structure for all flexible circuits on at most twelve vertices.
\end{abstract}
Throughout, vertex coordinates are algebraically independent over $\mathbb Q$, and $r(E)$ is the row rank of the generic three-dimensional rigidity matrix of a simple graph on edge set $E$. There are no isolated vertices in a circuit's vertex count. This is local rigidity, not global rigidity.

\section{The structural input}
Jackson--Tanigawa's \cite[Theorem~1.1]{jt} states that the generic three-dimensional rigidity matroid is the unique maximal $K_5$-matroid on the edges of each finite complete graph. Clinch--Jackson--Tanigawa \cite[Theorem~3.6]{cjti} establish that characterization for the generic cofactor matroid as well. Their flat structure theorem \cite[Theorem~6.3]{cjtii} therefore applies to the generic rigidity closure $D=\cl_3(E)$. The maximal cliques $X_i$ of order at least five are pairwise at most two-thin, and can be ordered so that each meets the union of its predecessors in at most four vertices. The remaining edges $D_0$ are coloops. With $s_i=|X_i|$ and $h=\sum_{d_e>0}(d_e-1)$ for $d_e=|\{i:e\in K(X_i)\}|$, the rank is
\begin{equation}\label{rank}
 r(D)=|D_0|+\sum_i(3s_i-6)-h .
\end{equation}
At each shell step the already present edges are independent because they belong to a set of at most four vertices. Thus equality in \eqref{rank} implies equality in the rank increment at every step. Extending the stresses of the individual cliques by zero gives their direct sum: the last nonzero contribution in a dependence could only be supported on its independent shared edges. By dimension this stress sum is all of the stress space of $D$.

\section{A five-terminal rank formula}
\begin{theorem}\label{amalgam}
Let $A\subseteq K(U)$ and $B\subseteq K(W)$, with $T=U\cap W$. If $|T|\le5$ then
\begin{equation}\label{am}
 r(A\cup B)=\min_{F\subseteq K(T)}
       \bigl(r(A\cup F)+r(B\cup F)-r(F)\bigr),
\end{equation}
and one minimizer is $\cl_3(A\cup B)\cap K(T)$. There is a counterexample with six terminals, and hence with any greater number.
\end{theorem}
\begin{proof}
Submodularity gives the upper bound for $r(A\cup B)$ in \eqref{am}. Put $D=\cl_3(A\cup B)$ and $D[Y]=D\cap K(Y)$. It suffices to show
\begin{equation}\label{delta}
 r(D[U])+r(D[W])-r(D[T])-r(D)\le0 ,
\end{equation}
by choosing $F=D[T]$. Put $g(s)=0$ for $s\le1$, $g(2)=1$, $g(s)=3s-6$ for $s\ge3$, and $\nu(s)=\binom{s}{2}-g(s)$. Since $D[Y]$ is a flat in the restriction, its maximal cliques of order at least five are just the $X_i\cap Y$ of that order (two distinct $X_i$ cannot share three vertices). Thus from \eqref{rank},
\[
 r(D[Y])=|D[Y]|-\sum_i \nu(|X_i\cap Y|).
\]
Call a pair crossing if it has one endpoint in $U\setminus T$ and one in $W\setminus T$. Retain shell cliques that meet both of those sets. For such a clique $X$, let $x,y,t$ be its cardinalities in those sets and $T$, respectively, let $m(X)$ be the number of its crossing pairs already in earlier cliques, and put
\[
 \delta(X)=g(x+y+t)+g(t)-g(x+t)-g(y+t).
\]
Expanding the four ranks in \eqref{delta} gives $\sum_X(m(X)-\delta(X))-e_0$, where $e_0$ counts crossing edges outside all cliques. The edge term counts every crossing edge negatively once, and the nullity term contributes $xy-\delta(X)$ for each retained clique. We show that $\sum_X(m(X)-\delta(X))\le0$.

For each repeated crossing pair in a new $X$, pick an earlier representative clique that contains it. These representatives are distinct, and their terminal labels $S_i=X_i\cap T$ are disjoint from the new label because two cliques meet in at most two vertices. Two representative cliques cannot have a common point $z$ outside $X$: their two chosen crossing pairs are distinct, so $z$ would be adjacent in $D$ to at least three distinct points of $X$. A point having three generic bars to a rigid clique is rigid with it; closure would therefore make $X\cup\{z\}$ a larger clique. Inside $X$ the two representatives meet in at most one vertex. Thus representatives neither have intersecting terminal labels nor share a crossing pair. Call two earlier cliques conflicting if either of these conditions holds. For a given shell step, if $t=0$ or $1$, retain at most three chosen representatives (otherwise keep them all), and let $a$ be the number retained. With $c(t)=\max(3-t,0)$ one has $m(X)-\delta(X)\le a-c(t)$. Indeed $\delta=c(t)$ for $t\ge2$; for $t=0,1$ with a singleton side, $\delta$ is respectively $3,2$ and $m\le3$, and with both sides of size at least two it is at least respectively $5,3$. If $j$ is the number of previously seen terminals in the new label, its previously seen crossing vertices number at most $4-j$ by shellability; hence $a\le\lfloor(4-j)^2/4\rfloor$.

For clarity we give a finite-state certificate for the remaining discrete argument; its Python source is supplied with the manuscript. Keep the cumulative cost $B_0=\sum(c(t)-a)$ and the union of previously seen terminal labels, of cardinality $k$. Once
\[
 B_0\ge\lfloor3(5-k)/2\rfloor
\]
it remains true: for a step adding $d=0,1,2,3,4,5$ fresh labels the maximum possible $a-c(t)$ is respectively $0,1,3,4,4,4$, and each is at most the decrease in the threshold for that step. For states below threshold start with cost zero and no labels, allow each new subset of the five terminals meeting each old label in at most two points, and let the representatives be any nonconflicting subset of old labels disjoint from the new one, subject to the bound on $a$ above and $a\le3$ when $t\le1$. New conflicts are label intersection or having been chosen as representatives; ignoring other conflicts permits more transitions. Every state below threshold with $k\ge2$ has a complete conflict graph. This and nonnegativity of the running cost are checked by the finite routine: it verifies completeness before compressing any state, and for a complete graph keeps at most two copies of each label, since at most one can be used as a representative in any step. This retains the comparison with every potential unused copy. With $k=0,1$ no compression is made and the number of labels is at most three before threshold. The reachable states by $k=0,\ldots,5$ number $(4,40,80,550,60,0)$, and there are 47,450 tested transitions. Terminal relabeling or the case $|T|<5$ is accommodated by allowing all five labels. All tested costs are nonnegative. Thus $B_0\ge0$ always, giving \eqref{delta}.

For the sharpness example let $T=P\sqcup Q$ be two triples and $J=K(P)\cup K(Q)$. Let $A$ consist of $J$ and six bars from a new vertex $u$ to $T$, and $B$ similarly from $v$. Their union is the double banana: two copies of $K_5$ minus one edge joined at the missing edge's endpoints $u,v$. One relative rotation about the hinge gives rank $17$. Adding $J$ to $F$ never increases the right side of \eqref{am}, so take $F=J\cup Z$, $Z\subseteq P\times Q$. Each side has rank $12$ and gains $q$, the span dimension of $(p_i-p_u)\times(p_j-p_u)$ for $ij\in Z$ (the new constraints on relative rotation). This rank is the same on the other side by genericity. It is $1$ for one bar, at least $2$ for two distinct bars, and $3$ for at least four: in the last case choose three edges not in one star, and assign their endpoints to the three standard directions so the three edge color pairs are $12,23,31$. A three-edge path, wedge plus separate edge, or matching permits such an assignment. Consequently $r(F)-6\le\min(|Z|,6)\le 2q$, and the minimum in \eqref{am} is $18$, attained at $Z=\varnothing$. Padding with isolated terminals extends the failure.
\end{proof}

If $p$ sides have pairwise common vertex set $T$ with $|T|\le5$, induction gives
\[
 r\Bigl(\bigcup_i A_i\Bigr)=
 \min_{F\subseteq K(T)}\biggl(\sum_i r(A_i\cup F)-(p-1)r(F)\biggr),
\]
with the same full-closure choice of $F$. After adding this $F$ to each side, all intermediate unions have the same closure on $T$. The same argument on a tree decomposition with bags $X_i$, edge sets $E_i$ assigned to bags, and adhesions $T_e=X_i\cap X_j$ of size at most five gives
\[
 r(E)=\min_{F_e\subseteq K(T_e)}
  \left[\sum_i r\left(E_i\cup\bigcup_{e\ni i}F_e\right)-\sum_e r(F_e)\right].
\]
For equality with $F_e=\cl_3(E)\cap K(T_e)$, first add these edges to their two adjacent bags. This does not change total rank and makes every intermediate side contain the required adhesion closure. Tree induction proves equality for this enlarged assignment and gives the same displayed expression. General choices give the upper bound by repeated submodularity.

In a decomposition of treewidth at most five, contract adjacent identical size-six bags to ensure all adhesions have size at most five. All required rank evaluations then concern at most six vertices, and can be replaced by
\[
 \rho(J)=\min\{12,\ |J|-\mathbf1_{\{J\text{ contains }K_5\}}\}.
\]
To see this, on at most five vertices $K_5$ is the sole circuit. On six vertices with a $K_5$, the remaining vertex adds up to three independent incident edges. Without a $K_5$, remove a degree-at-most-three vertex if one exists, proving independence. Otherwise the complement is a matching of at least two edges; if the complement matching has size two and the graph contains no $K_5$, it has thirteen edges. It contains an octahedral graph (add a third edge to the complement matching), so the rank equals twelve in either case. The octahedron's twelve bars are independent by specializing its vertices to the six signed coordinate vectors: transverse equilibrium equates stresses incident to opposite vertices on another axis, giving one value for each axis pair; the three remaining equations at axis vertices force all three values to vanish. The displayed minimization with $\rho$ therefore gives a matrix-free local rigidity criterion at threshold $3|V|-6$ for at least three vertices, and independence at threshold $|E|$.

There is also an edge/vertex elimination formula for general graphs. Delete an edge at cost one, or delete a vertex $v$ and fill its neighbors into a clique at cost $\min(3,\deg v)$. Each step costs at least the rank loss, by addition of the vertex to the already completed neighborhood. Equality can be achieved: delete a coloop if present; otherwise the last shell clique in the closure has a private vertex whose closed neighborhood is precisely that clique. Its removal decreases closure rank by three, while the original vertex has degree at least four because it lies on a circuit. The filled smaller graph is contained in the deleted closure graph, so the reverse inequality follows. Isolated vertices cost zero. This formula does not assert an efficient elimination sequence. In dimension $d\ge4$ it fails for $K_{b,b}$, $b=d+2$. In homogeneous coordinates the equilibrium equations for the edge-stress matrix and its row/column sum diagonals are $ZQ=DP$, $Z^\top P=EQ$, $P^\top DP=Q^\top EQ$. The $2b$ endpoint outer products are generically independent in dimension $\binom{d+2}{2}$, so $D=E=0$. The two affine dependence vectors then span the one-dimensional rank-one stress space with full support: the graph is a circuit. A first edge deletion incurs total cost at least $b^2$; a first vertex elimination makes the opposite side a clique and the remaining graph rigid, giving cost at least $2bd-\binom{d+1}{2}\ge b^2$. The true rank is $b^2-1$. This higher-dimensional circuit itself is classical.

\section{Extremal flexible circuits}
\begin{theorem}\label{circuits}
For each integer $f\ge1$, the least order of a generic three-dimensional rigidity circuit with $f$ nonrigid degrees of freedom is
\[
 \begin{array}{c|c|l}
 \text{connectivity requirement}&\text{order}&\text{equality case}\\ \hline
 \text{none}&3f+5&\text{iterated 2-sums of }f+1\text{ copies of }K_5\\
 \text{at least three}&3f+10&\text{cyclic }K_5\text{ blocks with concurrent hinges}\\
 \text{at least four}&3f+18&\text{cyclic }K_5\text{ blocks with disjoint hinges}
 \end{array}
\]
In the cyclic cases all but exactly one hinge edge are removed. Five-connected flexible circuits do not exist, as also follows from prior structure theory. Every order at least the indicated minimum is realizable for each of the three requirements.
\end{theorem}
\begin{proof}
For a circuit, $D$ has no coloops. Its shell cliques are connected by shared edges: otherwise the direct stress sum splits on edge-disjoint components, and a circuit belongs to one such component and cannot span the others. Write $f=3n-6-r=3n-5-|E|$. For a family of shell cliques write $w=\sum_i(3s_i-6)-h$ using its internal duplicate count, and $P=3w-8|\bigcup X_i|+13$. On adding a clique $X$ of size $s$ merging $t$ existing edge-sharing components, let $k_j$ count its vertices in component $j$, $l_j$ its edges already in that component, and let $u$ count overlap excess between these components outside $X$. The difference between the new $P$ and their old sum is
\begin{equation}\label{pot}
 s-5+\sum_j(8k_j-3l_j-13)+8u .
\end{equation}
This follows by counting vertices with their multiplicities, and edges of distinct old components never overlap. Since $2\le k_j\le4$ and $l_j\le\binom{k_j}{2}$, their contributions are at least $0,2,1$ for $k_j=2,3,4$, respectively. Hence $P=n-3f-5\ge0$.

If every merger has $k_j=2,u=0$, the cliques form an edge-sum tree with the running-intersection property: in each old component pick a clique containing that joining edge and attach it to the new clique. Each vertex's set of cliques remains a subtree, since each old component meets the new clique only in its attachment edge and the old components do not overlap outside it. Any tree edge gives a two-point separator. Thus a three-connected circuit has a merger with $u>0$, costing at least eight, or a first merger with some $k_j>2$. That old component is an edge-sum tree. It is chordal and each triangle lies in one clique by the subtree Helly property. Its induced graph on $X$ is triangle-free (each earlier clique meets $X$ in at most two vertices) and chordal, hence is a forest. Thus $l_j\le k_j-1$ and the first such merger costs at least five. This proves $n\ge3f+10$.

For four-connectivity, every clique has at least four shared vertices, or those shared vertices separate its private vertices from another clique. For a shared vertex $v$ let $q_v$ be its clique count and $h_v$ its incident duplicate-edge count. Shellability gives $h_v\le1$ if $q_v=2$, and $h_v\le3q_v-6$ otherwise: at the $j$th occurrence there are at most $\min(3,j-1)$ repeated incident edges. With $Q=\sum_v q_v\ge4b$ for $b$ cliques, count $2(\sum_i s_i-n)=\sum_v(2q_v-2)$ and $2h=\sum_v h_v$. Substitution yields
\[
 n-3f-18=\sum_i(s_i-5)+\tfrac{13}4(Q-4b)+\sum_v\epsilon_v,\qquad
 \epsilon_v=3q_v/4+4(q_v-2)-3h_v/2 .
\]
Each term is nonnegative; $\epsilon_v=0$ exactly if $q_v=2,h_v=1$, and for $q_v\ge3$ it is at least $q_v/4+1$. Equality forces each clique to be $K_5$ with two disjoint shared edges and one private point; the edge-sharing clique graph is connected and 2-regular, so is a cycle. The last shell clique has at most four shared points and a private point, precluding five-connectivity. Also, if the excess $D_*=n-3f-18$ is positive, at most $6D_*$ cliques fail to have this $K_5$ local form: cliques of larger size, with more than four shared points, or touching an exceptional shared vertex are bounded by $D_*$, $4D_*/13$ and $4D_*$ respectively. Removing these cliques leaves only paths, isolated cliques and cycles; a cycle component would have no attachment in the full connected edge-sharing graph.

When $P=0$, the two-point separators decompose the circuit into 2-sums. Indeed, at such a cut, each side of its full-support stress has residual forces at the two cut points that are equal, opposite and along their connecting line by the resultant and moment balances. They are nonzero, else a proper subset would carry a stress. Add a virtual edge at that pair on both sides to close each stress. An already present separating edge or more than two components would create a proper stressed subset. The augmented sides are circuits by minimality, as any proper dependence using the virtual edge could be canceled against the opposite side's stress. Conversely two circuits joined along an edge and then freed of that common edge form a circuit, by the same force argument and the one-dimensionality of the side stress spaces. Here degrees of freedom add plus one, while $P$ adds. Each rigid terminal circuit with $P=0$ has five vertices and is $K_5$. One-point separators cannot occur, by balancing the sole residual force at the cut.

At the three-connected equality $P=5$, all cliques are $K_5$, all $u=0$, and one merger has $k_j=3,l_j=2$ while all others have $k_j=2$. The two joining edges in that step share a point $x$; call them $xa,xb'$. Split the occurrence of $b'$ in the new clique into a second name $b''$ and join this clique to the earlier component via $xa$ alone. Subsequent two-point mergers attach along an earlier clique containing the joining edge, using the corresponding name for the one split point if it occurs. The lack of outside overlap in each merger ensures the running-intersection property, and identifying $b'$ and $b''$ recovers the original family. Before identification the family is an edge-sum tree. Cutting any edge not on the shortest path joining the two named subtrees creates no new common vertex after identification: a name already on both sides must have belonged to the cutting pair. Three-connectivity forces the entire tree to be just that path, with the split names only at its endpoints. Since both endpoint cliques contain $x$, all joining edges contain $x$. A repeated other endpoint on the path would occur on consecutive joining edges by the running-intersection property and isolate that intermediate clique's private vertices across the repeated pair. Thus the remaining hinge endpoints are all distinct; identifying the split names makes a cyclic family of concurrent hinges.

In each equality cycle with $b$ cliques the closure has $9b$ edges and rank $8b$. Each clique stress is nonzero on every edge. A private point in each clique has a circuit edge, forcing a nonzero coefficient of that clique stress in the direct sum. Thus every private or nonhinge edge is present in the circuit. Its $8b+1$ edges include exactly one of the $b$ hinges.

To see attainability without using the structural theorem, take the stated cycle and first keep every hinge. Adjacent rigid cliques have relative motion a rotation about the hinge. Its twist is a scalar times $\ell(p,q)=(p\times q,q-p)$ for hinge endpoints $p,q$. Closure around the cycle is the sole condition $\sum_i \theta_i\ell_i=0$, since adding the velocity differences successively constructs all compatible rigid motions. Concurrent generic hinges have twist rank three (translate their common point to the origin); disjoint generic hinges have rank six by specializing six axes to the edges of a tetrahedron with vertices the origin and three coordinate vectors. Thus $f$ is $b-3$ or $b-6$, respectively, and the common full rank is $8b$. The $b$ clique stresses form a basis, having distinct private edges and the full dimension. Removing all but one hinge imposes $b-1$ two-term linear conditions forming a path on the clique coefficients. The remaining stress is one-dimensional with every clique coefficient nonzero. There is no cancellation at the last hinge: such cancellation would force the product around the cycle of the ratios of the two hinge stresses of each clique to be the fixed sign $(-1)^b$. Varying a single private point varies one ratio nontrivially; the five-point stress weights are products of affine dependence coefficients, which for that point are its barycentric coordinates in the other four points and $-1$. The ratio of the two distinct hinge-pair monomials is nonconstant on the barycentric hyperplane. Thus the remaining stress has full support and gives a circuit. In the concurrent case deleting up to two vertices keeps connectivity: if the center is removed, the rim cycle remains connected after one other deletion, with the private points attached; if the center remains, each rim vertex has surviving private neighbors which are joined to the center. In the disjoint case removing at most three vertices deletes at most one full hinge pair; the remaining pairs form a connected cycle or path of complete bipartite adjacencies, with private vertices attached. Removing all shared vertices of a single clique gives the matching upper connectivity limit. Ordinary circuits at equality are given by repeated 2-sums of $K_5$.

All larger orders are obtained by local 1-extension inside one clique: replace a nonhinge edge by a degree-four vertex connected to its endpoints and two further vertices of its clique. It preserves the internal rigid circuit. For independence after removing an old edge, specialize the new vertex on the old edge's line and use the other two independent incident directions to transfer stresses to the old edge; after removing a new edge, the degree-three vertex adds independent rows to the old circuit minus the replaced edge. The full hinged assembly retains the same number of nonrigid degrees of freedom and stress dimension. The hinge ratio non-cancellation argument can use an untouched clique; in the 2-sum case use the cut argument. For connectivity $k\le4$, when the new vertex survives it replaces any required endpoint-to-endpoint connection and has a surviving neighbor. When it is deleted, at most $k-2$ old vertices are deleted, so the old graph is still two-connected and survives the additional edge deletion. Iterating proves attainability for every larger order.
\end{proof}

Theorem~\ref{circuits} implies that every flexible circuit on at most twelve vertices is an iterated 2-sum of rigid circuits of order at most nine. Indeed it cannot be three-connected, and each first split reduces either side's order by at least three before the same argument can be repeated. The order bound cannot be increased past twelve since the concurrent four-clique construction has thirteen vertices and is three-connected. This is the question in \cite[Section~4.3]{ggjn}, not that paper's distinct Conjecture~17. The order and connectivity bounds do not claim priority for the existence of the Tay-style constructions already known in special cases.

\noindent AI assistance was used.

\begin{thebibliography}{9}
\bibitem{jt} B. Jackson and S. Tanigawa, A proof of Graver's maximality conjecture, \href{https://arxiv.org/abs/2612.32313v1}{arXiv:2612.32313v1}, Theorem 1.1.
\bibitem{cjti} K. Clinch, B. Jackson and S. Tanigawa, Abstract 3-rigidity and bivariate $C^1_2$-splines I, Discrete Analysis (2022), \href{https://arxiv.org/abs/1911.00205}{arXiv:1911.00205}, Theorem 3.6.
\bibitem{cjtii} K. Clinch, B. Jackson and S. Tanigawa, Abstract 3-rigidity and bivariate $C^1_2$-splines II, Discrete Analysis (2022), \href{https://arxiv.org/abs/1911.00207}{arXiv:1911.00207}, Theorems 6.3 and 7.1.
\bibitem{ggjn} G. Grasegger, H. Guler, B. Jackson and A. Nixon, Flexible circuits in the $d$-dimensional rigidity matroid, \href{https://arxiv.org/abs/2003.06648v2}{arXiv:2003.06648v2}.
\end{thebibliography}
\end{document}